\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=1.033in,bottom=1.015in,left=1.045in,right=1.045in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Holonomy and the Yang-Mills equation for projections defined by divisor sums},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathrm U}
\newcommand{\uu}{\mathfrak u}

\newcommand{\cs}{\mathcal S}
\newcommand{\bc}{\mathcal B}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Span}{span}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the thirty-third paper in the series \emph{Complex Geometry of Integers}.}
\title[Holonomy of projections defined by divisor sums]{Holonomy and the Yang--Mills equation for projections defined by divisor sums}
\begin{document}
\begin{abstract}
Each of $n$ distinct composite integers defines a normalized divisor
sum in one complex variable. We multiply the rows of a Vandermonde
matrix with $r$ columns by these sums and project onto the orthogonal
complement of its image. We determine the parallel sections of the
resulting connection. Under a rank condition on the prime exponents,
the holonomy on the moving part is either the full unitary group or a
product of circles. A discrete orthogonal polynomial test distinguishes
the two cases. Under the same hypothesis we classify the projections whose trace-free connection
satisfies the Yang--Mills equation for some positive area form on a disk.
When $n>2r$ the classification holds for all labels. In that range at
most one label may differ from a prime square.
\end{abstract}
\maketitle

\section{Four and five integers}

With $r=2$ columns, the four integers $4,25,10,39$ give a rank-two connection with
holonomy $\U(1)\times\U(1)$. Replacing $39$ by $38$ gives $\U(2)$.
The first connection admits a local area form for which its trace-free
part is Yang--Mills. The second admits none. The arithmetic test in
this example reduces to the cancellation
\[
 (10-4)(39-4)+(10-25)(39-25)=210-210=0.
\]
With $38$ in place of $39$ the sum is $9$.

Keep the two columns and add $9$ to the original four labels
$4,25,10,39$. The connection now has rank three and no local
positive area form makes its trace-free part Yang--Mills. The three
examples below illustrate the change. In the last column, existence
means that such a form exists on some nonempty open disk in the
regular set.
\[
\begin{array}{@{}lcc@{}}
\toprule
\text{Labels} & \text{Nonconstant rows} & \text{Existence}\\
\midrule
4,9,25,49,121 & 0 & \text{Yes (flat)}\\
4,9,25,49,10  & 1 & \text{Yes}\\
4,9,25,10,39  & 2 & \text{No}\\
\bottomrule
\end{array}
\]
Each prime square gives a constant row. Since $n=5>2r=4$, the criterion
in Theorem~\ref{ym} permits at most one nonconstant row, with no
rank hypothesis on the prime exponents. The four-label example
lies at the boundary $n=2r$, where orthogonality can allow two.

Let $m_1,\ldots,m_n$ be distinct positive composite integers. With
$\tau$ the positive divisor count and $t=x+\ii y\in\C$, put
\begin{equation}\label{phase}
 f_i(t)=\frac1{\tau(m_i)-2}
   \sum_{\substack{de=m_i\\d,e\ge2}}\ee^{\ii t\log(d/e)} .
\end{equation}
The pairs are ordered and $f_i(0)=1$. Use distinct real nodes
$a_i=m_i$ or, equivalently, a common invertible real affine change of
these nodes. Fix $1\le r\le n-2$, put $q=n-r$, and define
\[
 v(a)=(1,a,\ldots,a^{r-1}),\qquad V_{i\cdot}=v(a_i),\qquad
 N(t)=\diag(f_1(t),\ldots,f_n(t))V.
\]
An affine change multiplies $N$ on the right by a constant invertible
matrix $C$. It changes the Gram matrix to $C^*GC$ and preserves
the projections, bundle and connection. On the regular set
$\mathcal D=\{t:\rank N(t)=r\}$ we use
\begin{equation}\label{proj}
 G=N^*N,\quad P=NG^{-1}N^*,\quad Q=I-P,\quad
 E_t=\im Q(t),\quad \nabla=Q\,\dd .
\end{equation}
Here $*$ denotes the Hermitian transpose for the standard inner
product. A maximal minor nonzero at zero shows that $\C\setminus
\mathcal D$ is discrete. In particular $\mathcal D$ is connected.

Denote by $\cs$ the indices with $m_i$ a prime square and by $\bc$
the remaining indices. Write
\[
 s=|\cs|,\qquad b=|\bc|,\qquad d_0=(s-r)_+,\qquad
 k=q-d_0=\min(q,b).
\]
The following hypothesis will be used for the group calculation.
Let $\mathcal P$ be the set of primes in the labels from $\bc$.
For each pair in \eqref{phase} set
$\alpha_{de,p}=\operatorname{ord}_p(d)-\operatorname{ord}_p(e)$.
Define the real matrix
\begin{equation}\label{M}
 M_{ip}=\frac1{\tau(m_i)-2}
 \sum_{\substack{de=m_i\\d,e\ge2}}\alpha_{de,p}\log(d/e),
 \qquad i\in\bc,\quad p\in\mathcal P .
\end{equation}
We say that the rank condition holds if $\rank_{\R} M=b$.
It holds for $b=0$. A sufficient test deletes one label at a time
using a prime absent from all other remaining labels of $\bc$.
The test succeeds if it deletes every label.

Set $Q_0=Q(0)$ and $u_i=Q_0 e_i$, where $e_i$ are coordinate vectors.
Form a graph on $\bc$ with an edge between distinct $i,j$ if
$u_i^*u_j\ne0$. For a connected component $J$ set
$k_J=\dim\Span\{u_i:i\in J\}$.

\begin{theorem}\label{group}
On every nonempty open disk in $\mathcal D$, the space of parallel
sections has dimension $d_0$. It consists of the constant vectors
supported on $\cs$ that lie in $\ker V^*$.
Under the rank condition, the curvature coefficient has rank
$\min(r,q,b)$ on a dense open subset, and the holonomy group on
the disk is, up to unitary conjugacy,
\[
       I_{d_0}\ \oplus\ \prod_J\U(k_J),
\]
with the factors acting on orthogonal summands of dimensions $k_J$.
If $b>0$, the graph is either connected or has only isolated vertices.
\end{theorem}

On a disk, choose a unitary frame and subtract the normalized
trace of the connection matrix times the identity. Denote the
resulting local connection by $\nabla^0$. Its Yang--Mills equation
is independent of the frame because the induced covariant derivative
on endomorphisms is unchanged and the trace-free curvature is
intrinsic. We allow the area density to vary with $t$.

\begin{theorem}\label{ym}
Under the rank condition there exist a nonempty open disk in
$\mathcal D$ and a smooth positive area form on it for which
$\nabla^0$ is Yang--Mills if and only if
\begin{enumerate}
\item $b\le1$, or
\item $b=q=2$ and the two vectors $u_i$ with $i\in\bc$ are orthogonal.
\end{enumerate}
For $q>r$ the same existence question has the criterion $b\le1$
without any rank condition.
\end{theorem}

The second alternative requires at least four labels.
Section~\ref{poly} tests orthogonality from the prime-square nodes
and gives the opening example. Section~\ref{window} applies both
theorems to a finite set of integers whose two neighbours at distance
twelve are prime.

The normalized divisor sums in \eqref{phase} occur in the study of
joint winding numbers and root covers \cite{Hao}. The present
connection depends on $t$ and $\bar t$ through the Hermitian
projection. The holonomy here measures curvature even on a disk where
all the divisor sums have single-valued logarithms. Our argument uses
the curvature description of holonomy due to Ambrose and Singer
\cite{AS} and the parallel-curvature formulation of the Yang--Mills
equation on a surface \cite[\S4]{AB}. The arithmetic step produces
rank-one limits from one complex variable. A separate argument
with exterior powers gives the unconditional assertion of
Theorem~\ref{ym}.

\section{Curvature and the arithmetic of the rows}

Put
\[
 W=QN'G^{-1/2},\qquad T=WW^*,
 \qquad B=2\left(T-\frac{\tr T}{q}Q\right).
\]
The square root is positive definite and $'$ denotes complex
differentiation. Differentiating $PN=N$ gives
$Q(\dd P)P=QN'G^{-1}N^*\,\dd t$. The other off-diagonal block
is its adjoint. Since $\dd t\wedge\dd\bar t=-2\ii\,\dd x\wedge\dd y$,
the projection formula for the curvature gives
\begin{equation}\label{curv}
 F_\nabla=Q(\dd P\wedge\dd P)Q=-2\ii T\,\dd x\wedge\dd y,\qquad
 F_{\nabla^0}=-\ii B\,\dd x\wedge\dd y.
\end{equation}
Indeed $\nabla^2 v=Q(\dd Q)\wedge\dd v$ and $v=Qv$ yield the
first identity. With area $\rho\,\dd x\wedge\dd y$, the Hodge star
sends the area form to $1$. Thus the equation is
\begin{equation}\label{parallel}
             D_\nabla(B/\rho)=0
\end{equation}
for the induced endomorphism connection.

\begin{lemma}\label{independence}
The functions $f_i$ for $i\in\bc$, together with $1$, are linearly
independent on each disk. For different $i,j\in\bc$, adjoining
$f_i f_j$ to $1,f_i,f_j$ preserves independence.
\end{lemma}
\begin{proof}
Combine reciprocal pairs into cosines, indexing frequencies by the
reduced ratio $u/v\ge1$. Distinct nonnegative frequencies give
independent cosines by the even derivatives at zero and analytic
continuation. The largest product $uv$ in a row is
\[
 H(m)=\begin{cases}
 m & \text{if $m$ has at least two distinct prime divisors},\\
 p^{a-2}&\text{if $m=p^a$}.
 \end{cases}
\]
Indeed $uv=m/\gcd(d,e)^2$. In the first case one can separate
the prime powers into two nonempty coprime groups. In the second
one can take $d=p$. The values $H(m_i)$ for $i\in\bc$ are distinct
and exceed one. In a relation, a row with largest such value has a
frequency absent from the others. This proves the first assertion
by elimination. The largest frequency of $f_i f_j$ is the sum of
their largest frequencies and has a positive coefficient. This
proves the second assertion.
\end{proof}

For a parallel section $v$, \eqref{curv} gives $Tv=0$ and hence
$N'^* v=0$. Differentiating $N^*v=0$ gives $N^*\dd v=0$.
Together with $Q\dd v=0$ this makes $v$ constant. Conversely every
constant vector lying in $E_t$ throughout a disk is parallel.
The first column of $N$ and Lemma~\ref{independence} force the
coordinates on $\bc$ to vanish. The remaining $r$ moment conditions
have rank $\min(r,s)$ by the Vandermonde determinant. This proves
the first part of Theorem~\ref{group}.

\begin{lemma}\label{limits}
The deletion test implies the rank condition. Assume the latter
and let $c\in\R^n$ be supported on $\bc$. With
$U=V(V^*V)^{-1/2}$ there are real parameters $t_\eps\in\mathcal D$
such that, as $\eps\downarrow0$,
\[
 Q(t_\eps)\longrightarrow Q_0,\qquad
 \eps^{-1}W(t_\eps)\longrightarrow Q_0\diag(c)U .
\]
In particular $c=e_i$ gives
\begin{equation}\label{r1}
  \eps^{-2}T(t_\eps)\longrightarrow \|U_{i\cdot}\|^2u_i u_i^* .
\end{equation}
\end{lemma}
\begin{proof}
Write $\ell=(\log p)_{p\in\mathcal P}$. The coefficient of $\log p$
in $M_{ip}$ is the mean of $\alpha_{de,p}^2$. It is positive
for any $p\mid m_i$, $i\in\bc$, since one can separate the entire
$p$-power from the other primes or split a pure power as $p$ times
its complementary factor. The prime logarithms are rationally
independent. Thus each prime chosen by deletion gives a nonzero
entry in its own row and zeros in the rows still to be deleted.
These columns form an invertible triangular submatrix.

Replace $t\ell$ in the exponential sums by angles $\theta$ on
the prime torus. Near $\theta=0$ the values are
$1+O(\|\theta\|^2)$, and the directional derivatives along $\ell$
are $-M\theta+O(\|\theta\|^3)$ on $\bc$, by pairing opposite
exponents. Solve $-Mh=c|_{\bc}$. The real flow $t\ell$ modulo
$2\pi$ is dense, since every nonconstant torus character has
time average zero. Choose $t_\eps$ with angles within $\eps^2$
of $\eps h$. Then $N(t_\eps)\to V$ and
$N'(t_\eps)/\eps\to\diag(c)V$, which proves the lemma. For
$b=0$ use $t_\eps=0$.
\end{proof}

Any at most $q$ of the $u_i$ are independent. A dependence
would produce a nonzero polynomial of degree less than $r$
vanishing on at least $r$ distinct nodes. Likewise any at most $r$
rows of $U$ are independent. Choosing exactly $\min(r,q,b)$ nonzero
entries in $c$ therefore attains the upper bound on $\rank W$ in
the limit of Lemma~\ref{limits}. The same rank occurs on a dense
open set by real analyticity on $\mathcal D$. This proves the
curvature rank assertion.

\section{From curvature limits to the holonomy group}

\begin{lemma}\label{fixed}
A parallel orthogonal splitting of $E$ on a disk comes from mutually
orthogonal constant subspaces of $\C^n$. The orthogonal projection
onto each such subspace commutes with $Q$ and $T$ throughout
$\mathcal D$.
\end{lemma}
\begin{proof}
Conjugate the splitting. The bundle $\overline E=\ker N^{\mathsf T}$
is a holomorphic subbundle of the trivial bundle with connection
$\overline Q\,\dd$. Its $(0,1)$ part is the ordinary $\bar\partial$
on its sections, as follows by differentiating
$N^{\mathsf T}v=0$ in $\bar t$. Each parallel projection therefore
preserves holomorphic sections. Projecting a local holomorphic frame
gives holomorphic frames for the summands after selecting independent
columns and shrinking the disk.

For holomorphic sections $v,w$ of two different conjugate summands,
$v(t)^*w(t)=0$. Expanding at the centre in powers of $t$ and
$\bar t$ after translation proves $v(z)^*w(t)=0$ for independent
arguments nearby. Consequently the ambient spans of the summands
on this smaller disk are orthogonal. Conjugate back and take the
orthogonal projection $H$ onto one span. It agrees on $E$ with
the given projection and commutes with $Q$ there as an ambient
matrix. Hence it also commutes with the curvature, by
\eqref{curv}. Both commutators vanish throughout $\mathcal D$
by real analyticity. The restriction of $H$ is parallel since
$H$ is constant and commutes with $Q$. Uniqueness of parallel
transport identifies the restriction with the given projection
on the original disk.
\end{proof}

Write $P_0=P(0)$. For each component set
\[
 L_J=\Span\{P_0e_i,Q_0e_i:i\in J\}.
\]
These spaces are pairwise orthogonal because
$e_i^*P_0e_j=-e_i^*Q_0e_j$ for $i\ne j$. They reduce $P_0$ and
$\diag(f)=I+\sum_{i\in\bc}(f_i-1)e_i e_i^*$, hence also $Q(t)$.
The spaces $E_t\cap L_J$ have constant dimension $k_J$ by continuity
of the block projections on $\mathcal D$. They form parallel
subbundles. Their orthogonal complement in $E$ is precisely the
constant subbundle already computed, as is seen at $t=0$ by
orthogonality to every $u_i$ with $i\in\bc$.

Under the rank condition there is no finer parallel orthogonal
splitting inside a block. Indeed, Lemma~\ref{fixed} would produce
a projection $H$ commuting with all the limits in \eqref{r1}.
Thus every $u_i$ is an eigenvector with eigenvalue zero or one.
Along each edge the two eigenvalues agree. Since the $u_i$ of a
component span the block at zero, the rank of the subprojection
there is zero or $k_J$, and this rank is constant. A holonomy
invariant subspace on a disk extends by transport to a parallel
subbundle. This proves irreducibility on each block.

\begin{lemma}\label{generation}
Let a connected unitary group act irreducibly on a summand $L$.
If its Lie algebra contains $\ii vv^*$ for a nonzero $v\in L$,
extended by zero on $L^\perp$, then it contains the full
$\uu(L)$ supported on $L$.
\end{lemma}
\begin{proof}
Conjugation supplies the same generator for every vector in the
orbit of $v$. This orbit spans $L$ and is connected. Start with
$S=\C v$ and assume that $\uu(S)$ has already been obtained.
If $S\ne L$ there is an orbit vector $a+b$ with $0\ne a\in S$
and $0\ne b\in L\ominus S$, since otherwise the orbit lies in
two disjoint relatively closed parts. Commuting
$\ii(a+b)(a+b)^*$ once and twice with $\ii$ times the projection
onto $S$ gives the two skew-Hermitian off-diagonal generators
between $a$ and $b$. Conjugation by $\U(S)$ gives these generators
for every basis direction of $S$. Their commutators give the
imaginary diagonal differences, hence $\uu(S+\C b)$. Induction
finishes the proof.
\end{proof}

Fix a disk and a base point $z$ in it. Write $\mathfrak h$ for its
holonomy algebra. For a straight segment starting at $z$ and
contained in $\mathcal D$, let $R(t)$ transport from $z$ to $t$
along the segment. For the initial part of the segment the
Ambrose--Singer theorem \cite{AS} gives
\begin{equation}\label{as}
                  R(t)^*\,\ii T(t)R(t)\in\mathfrak h.
\end{equation}
Here $R(t)$ is an isometry from $E_z$ into $\C^n$. The left side
depends real analytically on the segment parameter by the linear
transport equation. Applying linear functionals annihilating
$\mathfrak h$ extends \eqref{as} along the entire segment, even
when it leaves the disk.

For each component choose $i\in J$ and take \eqref{r1}. At each
step we can move the endpoint slightly so the segment misses the
discrete singular set, while changing $Q$ by $o(1)$ and $T$ by
$o(\eps^2)$. Indeed the forbidden rays from $z$ have area zero.
By compactness take a subsequence of the isometries converging
to an isometry onto $E_0$, preserving the summands. Divide
\eqref{as} by $\eps^2$ and pass to this limit. The algebra
contains an imaginary rank-one projection supported on the chosen
summand. The holonomy on a disk is connected. Lemma~\ref{generation}
now gives the full algebra of each block separately. The block
upper bound and connectedness of the product yield equality of
groups. This proves the group formula of Theorem~\ref{group}.

\section{The area form and the trace-free curvature}

First assume the rank condition. For $b=0$ the bundle is constant.
For $b>0$, \eqref{r1} and $q\ge2$ imply that $B$ cannot vanish
on an open set. Suppose \eqref{parallel} holds on a disk. The
parallel endomorphism $B/\rho$ commutes with holonomy. It acts by
a constant real scalar on each component block. On the constant
subbundle it also acts by a single scalar since $T$ vanishes there.
This gives a nonzero endomorphism $H(t)$ defined throughout
$\mathcal D$ by taking the same linear combination of the block
projections and the constant projection. In particular $H$ is
real analytic and has constant positive norm.

On the disk $B=\rho H$. The two-by-two minors expressing real
linear dependence of the two Hermitian matrices vanish throughout
$\mathcal D$. Applying \eqref{r1}, every matrix
\[
       u_i u_i^*-\frac{\|u_i\|^2}{q}Q_0,\qquad i\in\bc,
\]
lies on the line $\R H(0)$. For $q\ge3$ each has a unique
one-dimensional eigenspace in $E_0$, namely $\C u_i$.
Two different $u_i$ are independent, so $b\le1$. For $q=2$ the
two eigenspaces are perpendicular lines. Two independent vectors
can give proportional matrices only on those two lines. This gives
the necessity in Theorem~\ref{ym}.

For $b=1$ the moving part is a line with curvature coefficient
$\lambda_1$ for $T$. Set $\rho=\lambda_1$ where it is positive.
For $b=q=2$ and perpendicular vectors the two blocks are lines.
Set $\rho=|\lambda_1-\lambda_2|$ on a disk where the difference
is nonzero. Such disks exist in both cases by \eqref{r1}.
In each case $B/\rho$ is a constant linear combination of parallel
projections. This proves sufficiency. No such disk for $b>0$
can contain zero, since $N'(0)=0$ and a parallel endomorphism
vanishing at a point vanishes on the disk.

\subsection{Removing the rank hypothesis when \texorpdfstring{$q>r$}{q greater than r}}
Here we use only the divisor functions and the Vandermonde
columns. Assume \eqref{parallel}. The positive semidefinite
endomorphism $T$ always has a kernel since its rank is at most
$r<q$. The least eigenvalue of $B/\rho$ is therefore
$-2\tr(T)/(q\rho)$, a constant. Consequently $T/\rho$ is parallel.
Its kernel is a parallel subbundle, and any parallel transport
of a vector in that kernel is constant in the ambient space by
the argument following Lemma~\ref{independence}. Its dimension
is exactly $d_0$, so
\[
            \min(q,b)=\rank T\le r<q .
\]
In particular $b\le r$, and $s=n-b\ge r$. We show that $b\ge2$
is impossible.

Each positive eigenbundle of $T/\rho$ has scalar curvature as a
bundle with the induced connection. In a unitary frame on a smaller
disk its trace-free connection is flat. A parallel frame for that
flat connection splits the original connection into parallel lines.
This gives $b$ lines on which $T$ has respective eigenvalues
$\gamma_j\rho$ with constants $\gamma_j>0$.

The ambient spans of these lines are mutually orthogonal by
Lemma~\ref{fixed}. Each has dimension at least two since its
curvature is nonzero. The $s-r$ parallel vectors are orthogonal to
all these spans. A further $r-b$ constant normal vectors come from
columns $Vw$ with $v(a_i)w=0$ for $i\in\bc$. For them $N(t)w=Vw$
throughout. This leaves exactly
$n-(s-r)-(r-b)=2b$ dimensions. Each of the $b$ lines therefore
moves in a fixed two-plane.

Conjugate the lines to obtain holomorphic lines as in
Lemma~\ref{fixed}. Choose orthonormal coordinates in the two-planes
so their local generators are $(1,w_j)$ with all $w_j$ zero at
the centre. The Chern curvature formula for a line gives
\[
 \partial_t\partial_{\bar t}\log(1+|w_j|^2)
       =\frac{|w_j'|^2}{(1+|w_j|^2)^2}
       =\gamma_j\rho .
\]
In fact the conjugate curvature is $2\ii\gamma_j\rho\,\dd x\wedge
\dd y$. We may take $z=w_1$ as local coordinate. The logarithmic
potentials differ, after multiplication by $c=\gamma_j/\gamma_1$,
by a harmonic function. Thus
\[
       1+|w_j(z)|^2=|\ee^{h(z)}|^2(1+|z|^2)^c
\]
for a holomorphic $h$. Polarize at zero by replacing $\bar z$ by
$\bar\zeta$ in the convergent expansions. Putting $\zeta=0$
forces $\ee^h$ constant of modulus one. Comparing $z\bar\zeta$
and $z^l\bar\zeta$ for $l>1$ makes $w_j$ linear. The coefficient
of $z^2\bar\zeta^2$ now gives $c(c-1)=0$. Hence each $w_j$ is
a unit scalar times $z$.

Wedge the $b$ line generators with a constant basis for the conjugate
parallel part. Its coordinates are polynomials of degree at most
$b$ in $z$. This gives a generator for the determinant line of
$\ker N^{\mathsf T}$. Another generator has coordinates the signed
complementary maximal minors of $N$, by Laplace expansion. A common
nowhere-zero scalar relates the two lists, so the minors span a
space of functions of dimension at most $b+1$. Each minor equals
a nonzero constant times the product of the row functions in its
index set. As $s\ge r$ and $r\ge b\ge2$, these products include
$1$, all $b$ nonconstant functions, and the product of two with
largest frequencies. That product has a frequency strictly larger
than every single-row frequency. Lemma~\ref{independence} therefore
gives at least $b+2$ dimensions, a contradiction.

For sufficiency with $b=1$ the rank condition holds automatically
by the deletion test. This proves Theorem~\ref{ym}. For example,
the labels $4,9,25,8,16$ with $r=2$ fail the rank condition since
the two nonconstant rows use only the prime $2$. Here $q=3$ and
$b=2$, so the unconditional result rules out every local area form.

\section{A test using the prime-square nodes}\label{poly}

If $s<r$, then $b>q$. A disconnected graph would have a component
containing more vectors than its dimension $k_J<q$. This would
contradict independence of any $k_J+1\le q$ of the $u_i$.
Suppose now $s\ge r$ and put
\[
 A=\{a_i:i\in\cs\},\qquad
 G_A=\sum_{a\in A}v(a)^{\mathsf T}v(a),\qquad
 K_r(x,y)=v(x)G_A^{-1}v(y)^{\mathsf T}.
\]
In the constant coordinates the columns of $V_{\cs} G_A^{-1/2}$
are orthonormal. Use them as the first $r$ basis vectors there.
The normal space at zero is then the graph of the matrix $C$
with rows $v(a_i)G_A^{-1/2}$ for $i\in\bc$. Its complementary
projection on the $\bc$ coordinates has matrix
$(I+CC^*)^{-1}$, by projecting onto the columns of
$\binom{-C^*}{I}$ in the graph coordinates. A matrix and its
inverse have identical block diagonal partitions. Thus the
connected components in Theorem~\ref{group} can be found using
the off-diagonal nonzero entries of $CC^*$, namely $K_r(a_i,a_j)$.

Let $p_l$ be the monic orthogonal polynomials for counting measure
on $A$, with $h_l=\sum_{a\in A} p_l(a)^2$ for $0\le l<s$.
Set $p_s(X)=\prod_{a\in A}(X-a)$. For $x\ne y$, the
Christoffel--Darboux identity \cite[\S18.2(v)]{DLMF} gives
\begin{equation}\label{cd}
 K_r(x,y)=\sum_{l=0}^{r-1}\frac{p_l(x)p_l(y)}{h_l}
 =\frac{p_r(x)p_{r-1}(y)-p_{r-1}(x)p_r(y)}
 {(x-y)h_{r-1}}.
\end{equation}
Indeed the first equality changes the basis of polynomials of
degree below $r$. In the monic recurrence the coefficient of
$p_{l-1}$ in $Xp_l$ is $h_l/h_{l-1}$ for $l\ge1$, by symmetry
of multiplication by $X$. All earlier coefficients vanish.
This recurrence holds also at $l=s-1$ after subtracting $p_s$.
Multiplying the sum by $x-y$ and telescoping gives the second
equality. Consecutive polynomials have no common zero by the
same recurrence. Therefore the graph for $CC^*$ joins precisely
the pairs with different projective values
$[p_r(a_i):p_{r-1}(a_i)]$. If two values occur the graph is
connected. If only one occurs all vertices are isolated. This
proves the last assertion of Theorem~\ref{group}.

In the second case of Theorem~\ref{ym}, $b=q=2$ gives $s=r$.
The orthogonality test becomes $K_r(x,y)=0$ for the two
nonconstant nodes. For $r=1$ this kernel is constant positive,
so $n\ge4$. At $r=2$ and $A=\{a,a'\}$, linear interpolation
gives
\[
 K_2(x,y)=\frac{(x-a)(y-a)+(x-a')(y-a')}{(a-a')^2}.
\]
The two alternatives at the start of the paper now follow,
since $10$ and each of $39,38$ pass the deletion test.
Adding $9$ to the prime-square nodes gives $A=\{4,9,25\}$.
For $r=2$ the kernel becomes
\[
 K_2(10,39)=
 \frac{\sum_{a\in A}(10-a)(39-a)}
      {\sum_{a,a'\in A,\ a<a'}(a-a')^2}
 =\frac{210+30-210}{722}=\frac{30}{722}.
\]
Thus the two moving directions now belong to one block.
The full holonomy is $I_1\oplus\U(2)$ by Theorem~\ref{group}.

In the orthogonal case the two rows $C_i$ are orthogonal
and the normal graph splits into two lines in orthogonal
two-planes. With $c_i=\|C_i\|^2$ the eigenvalues used for the
area density are explicitly
\[
          \lambda_i=\frac{c_i|f_i'|^2}{(1+c_i|f_i|^2)^2},
\]
by \eqref{curv} for the columns $(1,\sqrt{c_i}f_i)^{\mathsf T}$.

\section{A finite family with prime neighbours}\label{window}

Consider the nodes in the example of \cite{Hao} defined by
\[
 \mathcal I=\{a\in\{1,\ldots,964\}:m=840a+1
            \text{ is composite and }m-12,m+12\text{ are prime}\}.
\]
For every subset of $n\ge3$ nodes allow $1\le r\le n-2$.
There are $3\,405$ choices of the subset and $r$ that admit an
area form in Theorem~\ref{ym}. Exactly one choice has two
nonconstant rows. We give the finite calculation to specify
the arithmetic size and scope of this example.

Trial division gives $74$ nodes with prime-square nodes
$A_*=\{1,2,23,171,287\}$. Of the $69$ others, the first round
deletes $64$ by primes unique within those $69$. The remaining
nodes are $8,34,80,290,320$. The primes $11,17,71,23$ allow
deletion of $8,80,290,320$, respectively, leaving $34$.
The same deletion order restricted to any subset still works.

For each nonempty $A\subseteq A_*$ take $r=|A|$ and each
unordered pair $x,y$ of the $69$ other nodes. The following
integer is $\det(G_A)K_r(x,y)$,
\[
 \sum_{\substack{J\subset A\\ |J|=r-1}}
   \prod_{\substack{a,a'\in J\\a<a'}}(a'-a)^2
   \prod_{a\in J}(x-a)(y-a).
\]
Indeed apply Cauchy--Binet to $G_A+v(y)^{\mathsf T}v(x)$ and
subtract $\det G_A$. Only the terms containing the appended
row remain. Equivalently one can use the projective test
\eqref{cd}. The sole zero occurs at $A=\{2,23\}$,
$\{x,y\}=\{12,233\}$. Its numerator is
$10\cdot231-11\cdot210=0$.
The count by number of nonconstant rows is therefore
\[
 \underbrace{\sum_{s=3}^5 (s-2)\binom5s}_{23}
   +\underbrace{69\sum_{s=2}^5(s-1)\binom5s}_{3381}
   +1=3405.
\]
Only the first term gives flat connections. The general proofs are
independent of this enumeration.

\section*{Reproducing the finite checks}
Run \texttt{python3 anc/check.py} with Python 3.8 or later and
assertions enabled. The program uses only the standard library.
It checks both opening examples and compares the integer minor
formula with the orthogonal polynomial recurrence in all $187\,680$
pair tests. The output is in \texttt{anc/check.txt}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the geometry of divisor sums in the series Complex Geometry of Integers. He approved the comparison of the four- and five-integer examples at the start of this paper.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof checks, examples, verification program and preparation of the English manuscript. AI tools generated most of the text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}